\documentclass[12pt]{article}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{bookmark}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\D}{\mathbb D}
\newcommand{\sSet}{\mathsf{sSet}}
\newcommand{\cSet}{\mathsf{cSet}}
\newcommand{\pos}{\operatorname{Pos}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\F}{\mathcal F}
\newcommand{\Hrt}{\operatorname{Hartogs}}
\newcommand{\pow}{\mathcal P}
\newcommand{\Tree}{\mathcal T}
\newcommand{\EF}{\mathsf{Lad}^{*}}
\newcommand{\ff}{\mathbb F_2}
\newcommand{\eqev}{\mathrel{=^{*}}}
\newcommand{\seq}{\omega^{<\omega}}
\newcommand{\Nch}{N_{\!*}}

\title{Partial horns and the failure of bounded fibrant factorizations in a sheaf model of IZF}
\author{Zhenyu Sun}
\date{}
\hypersetup{pdftitle={Partial horns and the failure of bounded fibrant factorizations in a sheaf model of IZF},pdfauthor={Zhenyu Sun}}

\begin{document}
\maketitle

\begin{abstract}
A trivial cofibration from $X$ to a fibrant object gives a single size
bound for factoring all maps from $X$ to fibrant targets through fibrant
objects. Starting from a model of ZF with families of cofinal
sequences specified modulo eventual equality, we construct a sheaf
model of intuitionistic Zermelo--Fraenkel set theory in which this bound fails for a fixed countable wedge of
spheres. Fibrancy here means lifting against open boxes formed with all
monomorphisms. Even up to homotopy, no set suffices to bound the
intermediate object by subquotients in each degree. This rules out
the corresponding weak factorization systems on simplicial sets and
on Dedekind cubical sets. The same model contains a monic polynomial
with reductions having no initial algebra. We derive the required families in a Gitik symmetric
model under a large-cardinal hypothesis. On a space with two limits for the same sequence, partial horn
filling gives an operation invariant under finite changes. A chain
complex distinguishes its iterates by the difference of the values
at the two limit points.
\end{abstract}

\tableofcontents

\section{How large must the intermediate object be?}\label{sec:intro}

A single factorization of the map $X\to 1$ in a model category answers
a question about every map out of $X$. Indeed, if $X\to K$ is a trivial
cofibration with $K$ fibrant, then every map $X\to Z$ with $Z$ fibrant
extends to $K$. For simplicial sets we can read off a size bound
\[
                     S=\coprod_{m\geq 0} K_m .
\]
We could ask for considerably less. Allow the intermediate fibrant
object to depend on $Z$ and on the map, allow the triangle to commute
up to homotopy, and keep only the set $S$ fixed. To what extent does
the lifting property of the objects alone provide such a bound?

\subsection{The lifting property and the bound}

Work internally in intuitionistic Zermelo--Fraenkel set theory (IZF).
Write $I=\Delta[1]$. A map is an \emph{open-box fibration} if it has
the right lifting property against
\begin{equation}\label{eq:box}
 (B\times\{e\})\cup(A\times I)\ \into\ B\times I
 \qquad (A\into B\text{ any monomorphism},\ e=0,1).
\end{equation}
We use \emph{fibrant} for objects whose terminal maps have this property.
In ZFC these are the Kan complexes \cite[Corollary~8.5]{extension}.
The choice of \emph{all} monomorphisms in \eqref{eq:box} is essential.
Henry's constructive Kan--Quillen model structure, in the formulation
of Gambino, Sattler and Szumi{\l}o \cite{gss}, imposes decidability
conditions on cofibrations.

For sets $D,S$, write $D\preceq S$ if some subset of $S$ maps onto $D$.
Our source is the pointed wedge
\begin{equation}\label{eq:source}
 X=\bigvee_{s\in\seq} S^{d_s},\qquad
 S^d=\Delta[d]/\partial\Delta[d],\qquad d_s=|s|+2 .
\end{equation}
It has one vertex, no nondegenerate edges, and one positive-dimensional
nondegenerate simplex $\xi_s$ for each finite string $s$ of natural
numbers. In degree $m$ each simplex other than the basepoint is specified
uniquely by a string $s$ and an order-preserving surjection
$[m]\to[d_s]$. This gives a countable coding with decidable degeneracy.

\begin{theorem}\label{thm:main}
Over an external model of $\mathrm{ZF}+\EF$, as specified below, there
is a sheaf model of IZF satisfying the following assertion. For every
set $S$ there are a fibrant simplicial $\ff$-vector space $Z$ and a map
$u:X\to Z$ for which there is no diagram
\begin{equation}\label{eq:triangle}
 X\xrightarrow{a}K\xrightarrow{v} Z,\qquad
 va\simeq u,\qquad K\text{ fibrant},\qquad
 (\forall m\in\omega)\ K_m\preceq S .
\end{equation}
Here $\simeq$ is the equivalence relation generated by simplicial
homotopies. Both arrows are arbitrary maps of simplicial sets.
\end{theorem}

The order of the quantifiers matters twice. The source is fixed before
$S$ is given. Also, the subquotient witnesses in \eqref{eq:triangle}
need only exist separately in each degree. A family of injections $K_m\into S$ would in particular
give these subquotients.

\begin{corollary}\label{cor:main}
In this model, open-box fibrations cannot be the right class of a weak
factorization system on simplicial sets or on Dedekind cubical sets.
In particular, neither category admits a Quillen model structure with
the specified fibrations, for any choice of weak equivalences.
\end{corollary}

For simplicial sets the first paragraph proves the corollary, since
it uses only a left lifting property and one factorization. For cubes
we will transport just this one factorization. This avoids any need
to compare weak equivalences. All statements about failure of
factorization refer to first-order assertions about maps and sets.
For the class $\F$ defined by the box condition, the assertion
that fails is already
\[
 \forall f\ \exists i,p\quad
     (f=pi\ \wedge\ i\in {}^\pitchfork\F\ \wedge\ p\in\F),
\]
where $ {}^\pitchfork\F$ denotes the maps lifting on the left against
every member of $\F$. A single terminal map suffices to refute it.
There is no quantification over classes of weak equivalences.

\subsection{The external assumption}

In classical ZF, put $Q(A)=A^\omega/{\eqev}$, where $x\eqev y$ means
$x_i=y_i$ for all sufficiently large $i$. We use the following principle
$\EF$. For each ordinal $\theta$ there is a family
$(L_\alpha)_{0<\alpha<\theta}$ with $L_\alpha\in Q(\alpha)$ such that
\begin{equation}\label{eq:lad}
  \sup_{i\ge m}(\ell(i)+1)=\alpha
  \qquad(\ell\in L_\alpha,\ m\in\omega).
\end{equation}
At a successor $\alpha=\beta+1$ we use the class of the constant
sequence with value $\beta$. At a limit we are given the class of a
sequence cofinal on every tail. Knowing separately that each limit has
countable cofinality leaves open how to obtain the family of classes.
In Section~\ref{sec:gitik} we extract the family from the permutation
action in a symmetric model of Gitik \cite{gitik,schuerz}. A sufficient
hypothesis is the existence of the countable transitive ground model
of Section~\ref{sec:gitik}, including its well-order predicate and
strongly compact cardinals. We make no claim of optimal consistency
strength. The sheaf argument uses only $\mathrm{ZF}+\EF$.

\subsection{Two uses of a converging sequence}

The smallest example underlying the proof is a sequence converging to
two distinct points. A section supplied along the sequence determines
a germ at either point whenever we have a specified local extension
operation. Changing finitely many terms cannot affect the germ.
In Section~\ref{sec:fill} a missing face of a partial horn gives such
an operation. It turns spheres of dimension $d+1$ on the terms of the
sequence into one sphere of dimension $d$. Repeating the construction
at every node of a tree explains the dimensions in \eqref{eq:source}.

A filler might identify most of the inputs. We therefore construct
a target in which the difference of the values at the two limit points
records exactly the information needed to distinguish an arbitrarily
long prescribed sequence of iterates. The formula for this difference
comes from the boundary of the filled simplex. It holds for every
simplicial map $v$, even when the map has no relation to the choice of
fillers. We then apply Hartogs' theorem to a set of local sections
determined by $S$.

The use of ordinals to obstruct the existence of small algebras goes
back to Blass \cite[\S9]{blass}. For a related construction with
higher inductive types see Lumsdaine and Shulman \cite[\S9]{ls}.
In Section~\ref{sec:poly} we return
to that question. On the very same space, two applications of a single
operation with a reduction recover the whole input sequence modulo
eventual equality. This gives a monic polynomial with reductions
without an initial algebra, addressing both assertions of
\cite[Conjecture~9.2]{swan} under the same external hypothesis.

\section{A tree with two limit points at each node}\label{sec:tree}

\subsection{The space}

In the external ZF model let
$\Tree=\{s^+,s^-:s\in\seq\}$. Write $si$ for the string obtained by
appending $i$ to $s$, and $U_s$ for the set of both signed points of
every extension of $s$, including $s$ itself. Put
\begin{equation}\label{eq:opens}
\begin{aligned}
 P_s&=\coprod_{i<\omega} U_{si},&
 U_s^\pm&=\{s^\pm\}\cup P_s,\\
 V^\pm_{s,m}&=\{s^\pm\}\cup\bigcup_{i\ge m}U_{si},&
 U_s^+\cap U_s^-&=P_s .
\end{aligned}
\end{equation}
Take the $V^\pm_{s,m}$ of \eqref{eq:opens} as a neighborhood base at $s^\pm$. These sets
define a topology, since any point in a child cone appearing in the union
has its whole descendant cone there. Every nonempty open contains a
full cone $U_r$. We can thus pass from local witnesses on a cover of a nonempty
open to witnesses on a full copy of the tree (Figure~\ref{fig:tree}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[black!5,rounded corners=5pt] (-5.25,-.52) rectangle (5.25,1.1);
\node at (-2.65,2.33) {$s^+$};
\node at (2.65,2.33) {$s^-$};
\foreach \i/\xa in {0/-4.04,1/-1.62,2/.8,i/4.02}{
\draw[black!70] (-2.65,2.04)--(\xa,1.02);
\draw[black!70,dashed] (2.65,2.04)--(\xa,1.02);
\draw[fill=white] (\xa,1.02)--(\xa-.98,-.38)--(\xa+.98,-.38)--cycle;
\node at (\xa,.03) {$U_{s\i}$};}
\node at (2.47,.25) {$\cdots$};
\node at (0,-.9) {$P_s$};
\end{tikzpicture}
\caption{The shaded open is the disjoint union of the child cones.
Every neighborhood of either signed point contains all but finitely
many of these cones.}
\label{fig:tree}
\end{figure}

Two covers will be useful. The first, $U_s^+\cup U_s^-=U_s$, allows
a section on the positive side to be glued to a constant on the
negative side. For the second we may shrink the positive side to
\emph{any} neighborhood $V$ of $s^+$ in $U_s$. Then
\begin{equation}\label{eq:cover}
                           V\cup U_s^-=U_s .
\end{equation}
Consequently, sections with a common restriction to $U_s^-$ remain
distinct on every such $V$ if they were distinct on $U_s$.

\subsection{Local witnesses and the set of all sections}\label{sub:sem}

Let $H=\mathcal O(\Tree)$ and use the Heyting-valued universe $V^H$
with its sheaf interpretation \cite{fourman,streicher}. We write
$U\Vdash\varphi$ for forcing on an open $U$. An existential statement
holds on $U$ if witnesses exist on a cover of $U$. A negation holds on
$U$ if no nonempty subopen forces the assertion being negated.
In particular, a single internal function, once given, acts compatibly
with restriction to \emph{every} smaller open.

We recall why the interpretation and the sets needed below can be
formed without external choice. A name is a set of earlier names
weighted by opens. For a fixed formula the truth values of its instances
form a subclass of $H$ cut out by Separation. Thus arbitrary existential
and universal quantifiers use a union and the interior of an intersection,
respectively. For Collection suppose
$U\Vdash\forall x\in a\,\exists y\,\varphi(x,y)$, and write $U_b$ for
the weight of $b$ in $a$. Form the set of pairs $(b,V)$ with
$b\in\operatorname{dom}(a)$ and $V\subseteq U\cap U_b$ open for which
some name $c$ satisfies $V\Vdash\varphi(b,c)$. For each $b$ these opens
cover $U\cap U_b$. External Collection gives a set of names supplying
witnesses for all such pairs. Retain every matching witness with weight
$V$, taking unions for repeated names. This gives the required internal
collection. The usual name constructions for the other axioms use
weighted subnames for Power Set and induction on ranks for Set Induction.

If $a$ names a set $S$ over $U$, represent a section $x$ over an open
$V\subseteq U$ by
\[
 \{(b,W)\in\operatorname{dom}(a)\times H:
 W\subseteq V\cap U_b\cap\|x=b\|\}.
\]
The matching labels cover $V$, so equality of codes is precisely equality
forced over $V$. Separation in a power set gives the set $S(V)$ of
such codes. Compatible codes glue by taking their local labels with
the indicated weights. Equivalently, one mixes the names of the
matching labels over their opens by restricting their membership weights
and taking unions. Take the code of this mixed name afresh,
including \emph{all} its matching labels. A union of the original
codes could omit a label on a larger open obtained by gluing.
Hence already over the original open $U$ one has an
external set
\begin{equation}\label{eq:sections}
                   B_S=\coprod_{V\subseteq U\text{ open}} S(V).
\end{equation}
In particular, its formation precedes every subsequent restriction of
the proposed factorization.

Conversely, given a set-valued sheaf $F$, use labels $(V,x)$ for
$x\in F(V)$ with membership weight $V$ in the set of labels. Give a pair of
labels the relation value equal to the largest open in their overlap
on which their restrictions agree. This is an internal equivalence
relation, since reflexivity for a label is required only on its
support. Taking the internal quotient
recovers $F$ as the sheaf of sections by the gluing axiom. Maps are
encoded by their graphs. This description applies also to simplicial
objects and their structure maps. The strings, natural numbers and
finite simplices in \eqref{eq:source} have their usual locally constant
interpretations. All external sets, functions and ordinal recursions in
the construction belong to the chosen model of ZF.

\section{Partial horns and the descent in dimension}\label{sec:fill}

\subsection{Recovering a filling operation}

We first work in IZF. A truth value $p\in\Omega=\pow(1)$ will also
denote the corresponding constant simplicial set. Consider the inclusions
\begin{equation}\label{eq:partial}
 J_m^k(p)=\Lambda^k[m]\cup(p\times\Delta[m])\ \into\ \Delta[m],
 \qquad m\geq 1,\quad 0\leq k\leq m .
\end{equation}
A map from the domain is a horn together with a prescribed solution
under the hypothesis $p$. A \emph{partial horn filling operation} on
$K$ is one function that extends all maps $J_m^k(p)\to K$ for all
$m,k,p$. We impose no naturality with respect to simplicial operators
on the choices of extensions.

\begin{lemma}\label{lem:partial}
A simplicial set is fibrant for \eqref{eq:box} if and only if it admits
a partial horn filling operation.
\end{lemma}

\begin{proof}
The inequalities
$\mathrm{const}_k\leq\max(-,k)\geq\id$ give two homotopies on
$\Delta[m]$. Both preserve $J_m^k(p)$. Indeed a simplex missing some
$j\ne k$ can acquire at most the new vertex $k$, and under $p$ we have
the entire simplex. Start with the constant map at the given image of
$k$. Use the first homotopy on the subobject as side data for a box
with this initial map. The solution at the opposite end supplies the
map needed to start the second box, traversed from the other end.
Its solution extends the original partial horn. All the problems
form a set. Take their coproduct before the two lifts to obtain a
single function.

Conversely, filter a monomorphism $A\into B$ by the subobjects $B^n$
generated by $A$ and all simplices of dimension at most $n$, starting
with $B^{-1}=A$. Write $L=B_n$ and $D=(B^{n-1})_n$. Evaluation exhibits
$B^n$ as the pushout along
\begin{equation}\label{eq:skeleton}
 (L\times\partial\Delta[n])\cup(D\times\Delta[n])
              \ \into\ L\times\Delta[n]
\end{equation}
with the domain mapping to $B^{n-1}$. Here it is important that we
attach \emph{all} the $n$-simplices without taking a complement of $D$.

To check the identifications, any nonsurjective simplex operator lands
in the old part, and a surjective one has a section and so reflects
membership in the old part. Suppose $x\alpha=y\beta$, with
$\alpha,\beta:[l]\twoheadrightarrow[n]$. If $\alpha=\beta$, a section
gives $x=y$. Otherwise take a section $t$ of $\alpha$ through an index
where the operators differ, choosing one index in each of the other
finite interval fibers. Then $\beta t$ is a nonidentity monotone
endomorphism of $[n]$, hence factors through a smaller ordinal.
Thus $x=y\beta t$ is old and so is $y$. These cases account for every
identification in the pushout.

For $x\in L$ use the truth value $p=(x\in D)$. The prism
$\Delta[n]\times I$ has maximal simplices with vertex lists
\[
              0^0,\ldots,j^0,j^1,\ldots,n^1
                      \qquad(0\le j\le n).
\]
Starting at the bottom, attach them in order $j=n,\ldots,0$. Only the
face omitting $j^0$ is missing at that step. All other faces lie on
the sides, on the starting end or in the previous simplex. Starting
at the top reverses the order and the missing face omits $j^1$.
Under $p$ the whole prism is prescribed. Thus at each step the
intersection together with the prescription is exactly a partial
horn of the form \eqref{eq:partial}, including when $n=0$.
The given function performs these extensions for every $x$.
They agree by \eqref{eq:skeleton}, and recursion on $n$ fills the box.
\end{proof}

\subsection{Passing from the children to the parent}

Return to the external ZF model. On a full cone $U_r$ let $K$ be a
simplicial sheaf with a vertex $*$ and an internal filling function
for \eqref{eq:partial}. We will only need the part of the function
with $k=0$ and $m\ge 3$. Denote the constant simplices at $*$ by $0$
in all dimensions. For every extension $s$ of $r$, including $r$,
write
\[
 B_s(K)=\{x\in K_{d_s}(U_s): d_j x=0\ (0\le j\le d_s)\}.
\]
These are actual simplices. Taking homotopy classes here would introduce
a choice of representatives at the next step.

\begin{lemma}\label{lem:phi}
The filling function determines operations
\[
                 \Phi_s:\prod_{i<\omega} B_{si}(K)\longrightarrow B_s(K)
\]
which are invariant under changing finitely many inputs. Every output
restricts to $0$ on $U_s^-$.
\end{lemma}

\begin{proof}
Write $d=d_s$. The inputs $x_i$ glue over the disjoint union $P_s$
to a $(d+1)$-simplex with all faces zero. On $U_s^+$ use the truth
value represented by $P_s$ and take the partial horn
$J_{d+1}^0(P_s)\to K$ with zero horn and this prescribed simplex.
The specified filler $b$ satisfies
\[
                  d_j b=0\quad(j>0),\qquad b|_{U_{si}}=x_i .
\]
Now $d_0 b$ has all faces zero by $d_jd_0=d_0d_{j+1}$, and vanishes
on $P_s$. We may therefore set
\begin{equation}\label{eq:phi}
 \Phi_s((x_i))|_{U_s^+}=d_0 b,\qquad
 \Phi_s((x_i))|_{U_s^-}=0 .
\end{equation}
If two sequences agree from $m$ onwards, the partial horn problems
agree on $V^+_{s,m}$. Since one function gives the fillers, its two
values agree there. The outputs also agree on $U_s^-$. The cover
\eqref{eq:cover} gives equality on $U_s$.
\end{proof}

\subsection{Recursion without a choice of sequences}\label{sub:recursive}

The preceding argument explains why eventual equality is the right
quotient. Here is the common recursion we will use for both
factorizations and algebras. Suppose given sets $B_s$ with distinguished
elements $b_s$ and operations
$F_s:\prod_i B_{si}\to B_s$ invariant under finite changes. Fix an
ordinal $\theta>0$ and a family as in \eqref{eq:lad}. Define
\begin{equation}\label{eq:recur}
 x_{0,s}=b_s,\qquad
 x_{\alpha,s}=F_s\bigl((x_{\ell(i),si})_{i<\omega}\bigr)
 \qquad(0<\alpha<\theta,\ \ell\in L_\alpha).
\end{equation}
At stage $\alpha$ the previous rows give the inputs for any
$\ell\in L_\alpha$. Any two such sequences give the same entire row,
by strict equality in each $B_s$. Transfinite recursion with a unique
value now gives the array of rows. In particular we have made no
simultaneous choice of the $\ell$'s.

Nothing in this recursion ensures that successive rows are different.
An operation returning $b_s$ on every input would meet all its
hypotheses. To force the rows apart, we first construct a linear
operation whose iterates can be distinguished and then realize it as
a boundary operator.

\section{Detecting the iterates by a boundary}\label{sec:detect}

\subsection{A vector space for a prescribed ordinal}

For an $\ff$-vector space $V$, the quotient $Q(V)$ is the space of
sequences modulo finitely supported sequences. Given $\theta>0$, form
the following products by recursion on $\gamma<\theta$.
\begin{equation}\label{eq:product}
 A_{<\gamma}=\prod_{\delta<\gamma} E_\delta,\qquad
 E_\gamma=\ff\times Q(A_{<\gamma}),\qquad
 A=\prod_{\gamma<\theta}E_\gamma .
\end{equation}
The empty product is the zero space. Let $e\in A$ have coordinate
$(1,0)$ everywhere and define the linear map
\begin{equation}\label{eq:sigma}
 \sigma:Q(A)\longrightarrow A,\qquad
 \sigma([a_i])_\gamma=
       \bigl(0,[(a_i|_{<\gamma})_{i<\omega}]\bigr).
\end{equation}
Here $a|_{<\gamma}$ means projection onto $A_{<\gamma}$.
A finite change in the original sequence induces only a finite
change in every projected sequence. The initial bit distinguishes $e$
from every output. The remaining part of coordinate $\gamma$ records
what happened in all earlier coordinates.

\begin{lemma}\label{lem:sep}
For a family \eqref{eq:lad}, define
\[
 t_0=e,\qquad t_\alpha=\sigma([(t_{\ell(i)})_{i<\omega}])
             \quad(0<\alpha<\theta,\ \ell\in L_\alpha).
\]
Then $(t_\alpha)_\alpha\ne(t_\beta)_\alpha$ whenever
$\alpha<\beta<\theta$.
\end{lemma}

\begin{proof}
The recursion is well defined as in Section~\ref{sub:recursive}.
Induct on $\alpha$. For $\alpha=0$ use the initial bit. For
$\alpha>0$ take $\ell\in L_\alpha$ and $m\in L_\beta$. In each tail
there is an $i$ such that
\[
                       \ell(i)<\alpha\le m(i),
\]
by \eqref{eq:lad}. The two inputs differ in coordinate $\ell(i)$ by
induction. Their projections below $\alpha$ therefore differ at this
index $i$. The sequences of projections are not eventually equal,
which separates their classes in $Q(A_{<\alpha})$.
\end{proof}

The first infinite limit illustrates the order of the operations in
\eqref{eq:product}. Suppose $\theta>\omega$ and use the constant
representatives at successors stipulated after \eqref{eq:lad}. The sequences
$(t_i|_{<\omega})_i$ and $(t_{i+1}|_{<\omega})_i$ differ at every
index $i$, in coordinate $i$. Yet for each fixed $j<\omega$ the
coordinate $(t_n)_j$ is constant for $n>j$. This follows by induction
on $j$, since at a successor stage \eqref{eq:sigma} uses a constant
sequence projected to the finitely many lower coordinates. Thus the
two sequences are equal in the product of the individual quotients
but distinct in $Q(A_{<\omega})$.

\subsection{The difference at two points}

Put $\Tree_k=\{s^\varepsilon:d_s=k,\ \varepsilon\in\{+,-\}\}$. For
each open $V$ let
\[
              C_k(V)=\{c:V\cap\Tree_k\to A\}.
\]
All functions are allowed. Restriction makes $C_k$ a sheaf of vector
spaces, with $C_0=C_1=0$. A section over $W\subseteq V$ can be
extended by zero at every point of $(V\setminus W)\cap\Tree_k$.
This external operation commutes with passing from $(V,W)$ to
$(V',V'\cap W)$, so it supplies an internal operation on partial
sections. It never asks the internal logic to decide a truth value.

For $c\in C_{k+1}(V)$ and $s^\varepsilon\in V\cap\Tree_k$, put
\begin{equation}\label{eq:diff}
\begin{aligned}
 (\partial c)(s^\varepsilon)&=\sigma([(a_i)_{i<\omega}]),\\
 a_i &=
 \begin{cases}
 c((si)^+)-c((si)^-),& (si)^+,(si)^-\in V,\\
 0,&\text{otherwise}.
 \end{cases}
\end{aligned}
\end{equation}
Every smaller open containing $s^\varepsilon$ still contains all
sufficiently late child cones. Consequently restriction can change
only finitely many terms, and $\partial$ is a linear sheaf morphism.

\begin{lemma}\label{lem:delta}
The maps \eqref{eq:diff} satisfy $\partial^2=0$. If $s^+,s^-\in V$,
the functional
\[
              \Delta_s:C_{d_s}(V)\to A,\qquad
              \Delta_s(c)=c(s^+)-c(s^-)
\]
annihilates boundaries.
\end{lemma}

\begin{proof}
Formula \eqref{eq:diff} is independent of the sign of the parent.
Hence $\Delta_s\partial=0$ wherever both points occur. Every term
used to compute a second boundary is either such a difference or zero
by definition.
\end{proof}

At each $s$ take the global section $w_s\in C_{d_s}(\Tree)$ with
\begin{equation}\label{eq:seed}
             w_s(s^+)=e,\qquad w_s(y)=0\quad(y\ne s^+).
\end{equation}
It is a cycle. Its only possible contribution to a boundary is one
term at the parent, and a single term is zero in the quotient. The
root has no parent. Thus each generator in \eqref{eq:source} can be
assigned a global cycle even though its detection uses the smaller
open $U_s$.

\subsection{Realization as a fibrant target}

Write $\Nch Y$ for normalized simplicial chains over $\ff$, defined
as free chains modulo degenerate chains. In particular
$\Nch\Delta[m]$ has basis the nonempty subsets of $[m]$, graded by
cardinality minus one. A monotone map sends a basis element to the
image face if injective there, and to zero otherwise. Define
\begin{equation}\label{eq:realize}
 (Z_\theta)_m(V)=
       \operatorname{Hom}_{\mathrm{Ch}_{\ff}}
          \bigl(\Nch\Delta[m],C_*(V)\bigr).
\end{equation}
The face data and chain equations glue, and precomposition gives the
simplicial operators. We use this form of the Dold--Kan construction
only through its explicit formulas.

\begin{proposition}\label{prop:fibrant}
The simplicial vector space $Z_\theta$ is internally fibrant.
\end{proposition}

\begin{proof}
Over $V$ a partial horn \eqref{eq:partial} has a prescribed simplex on
an open $W\subseteq V$. Its horn fixes the chain values of all nonempty
faces except $D=[m]$ and $D_k=D\setminus\{k\}$. Extend the prescribed
value on $D$ by zero from $W$ to $V$, obtaining $b\in C_m(V)$. If
$c_j$ is the known value on $D_j$ for $j\ne k$, the boundary equation
over $\ff$ requires
\begin{equation}\label{eq:missing}
                        c_k=\partial b+\sum_{j\ne k}c_j .
\end{equation}
When $m\ge2$, applying $\partial$ gives exactly the boundary equation
on $D_k$. Each codimension-two face outside $D_k$ occurs twice, and
each one in $D_k$ occurs once. When $m=1$ there is no equation to
check on the missing vertex. On $W$ the prescribed solution satisfies
\eqref{eq:missing}, hence both new values agree with it there.
The construction commutes with every open restriction. Locally varying
$m$ and $k$ are handled on the opens where they are constant. We have
the single operation of Lemma~\ref{lem:partial}.
\end{proof}

Send the generator $\xi_s$ to the chain map with top value $w_s$ and
all proper face values zero. The cycle equation gives a simplicial map
\begin{equation}\label{eq:u}
                             u_\theta:X\longrightarrow Z_\theta .
\end{equation}
In \eqref{eq:missing}, the extension by zero made one particular
choice of the top value. The equation itself will detect the missing
face for \emph{any} choice made in an intermediate object.

\section{The obstruction to factorization}\label{sec:obstruction}

\subsection{What every simplicial map preserves}

For a simplex $z$ in \eqref{eq:realize} write $[z]_{\mathrm{top}}$ for its value
on the full vertex set. Taking this value gives a chain map
\[
              \epsilon:\Nch Z_\theta\longrightarrow C_* .
\]
Indeed, the top value of a degenerate simplex is zero and the chain
equation on the full vertex set is precisely the required boundary
identity. Here we form normalized chains internally on the underlying simplicial
set of $Z_\theta$. We apply a morphism of chain complexes to the section
represented by a simplex. This requires no identification of the
sections of a free module sheaf with the free module on its sections.

On a cone $U_r$ suppose we are given $X\xrightarrow a K\xrightarrow v
Z_\theta$, with a filling operation on $K$ for $J_m^0(p)$ in dimensions
$m\ge3$. Use the image under $a$ of the vertex of $X$ as basepoint.
For every extension $s$ of $r$ set
\[
 D_s:B_s(K)\longrightarrow A,\qquad
 D_s(x)=\Delta_s([v(x)]_{\mathrm{top}}).
\]

\begin{lemma}\label{lem:detect}
Suppose $\Nch(va)$ and $\Nch u_\theta$ are chain homotopic over $U_r$.
Then
\begin{align}
 D_s\bigl(a(\xi_s)|_{U_s}\bigr)&=e,\label{eq:initial}\\
 D_s\bigl(\Phi_s((x_i))\bigr)&=\sigma([(D_{si}(x_i))_{i<\omega}]).
 \label{eq:iterate}
\end{align}
\end{lemma}

\begin{proof}
The simplex $\xi_s$ represents a normalized cycle, since its faces
are constant in positive dimension. Compose the given chain homotopy
with $\epsilon$ and evaluate at this cycle. Its two images differ by
a boundary over $U_s$. Equations \eqref{eq:seed} and \eqref{eq:u}
and Lemma~\ref{lem:delta} give \eqref{eq:initial}.

For \eqref{eq:iterate}, let $b$ be the actual filler in
\eqref{eq:phi} and put $c=[v(b)]_{\mathrm{top}}$ on $U_s^+$.
Since $d_j b$ is constant for $j>0$, the chain equation gives
\[
                     [v(d_0 b)]_{\mathrm{top}}=\partial c .
\]
On $U_s^-$ the output in \eqref{eq:phi} is constant, so its image
has top value zero. The difference at the two points is therefore
$(\partial c)(s^+)$. But $c|_{U_{si}}=[v(x_i)]_{\mathrm{top}}$.
Substitution in \eqref{eq:diff} gives \eqref{eq:iterate}.
\end{proof}

The homotopy condition in the lemma follows from $va\simeq u_\theta$.
For a homotopy $H:Y\times I\to Z_\theta$ the prism operator sends
an $n$-simplex to the sum of the images under $H$ of the $n+1$ maximal
simplices of its prism. Internal faces cancel in pairs. The two ends
give the endpoint maps and the sides give the prism on the boundary.
If an input factors through a degeneracy
$[n]\twoheadrightarrow[n-1]$, the product of this surjection with
$\id_{[1]}$ identifies an adjacent pair of vertices on each maximal
simplex. Thus the operator descends to normalized chains. Adding the
operators works for a finite zigzag, since the coefficients are in
$\ff$. This also shows why based homotopies are unnecessary.

\subsection{An injection that survives restriction}

\begin{proposition}\label{prop:inject}
Under the hypotheses of Lemma~\ref{lem:detect}, for a family
\eqref{eq:lad} of length $\theta$ there is an external injection
\[
                   \theta\into K_{d_r}(U_r).
\]
The images of the positive ordinals remain pairwise distinct on
\emph{every} neighborhood of $r^+$ in $U_r$.
\end{proposition}

\begin{proof}
Use \eqref{eq:recur} simultaneously for all descendants of $r$,
with $B_s=B_s(K)$, $b_s=a(\xi_s)|_{U_s}$ and $F_s=\Phi_s$.
Lemma~\ref{lem:phi} supplies strict invariance. By
\eqref{eq:initial}--\eqref{eq:iterate} and transfinite induction,
\[
                          D_s(x_{\alpha,s})=t_\alpha
                      \qquad(\alpha<\theta).
\]
Lemma~\ref{lem:sep} separates these values, so
$\alpha\mapsto x_{\alpha,r}$ is injective. Every $x_{\alpha,r}$ with
$\alpha>0$ is zero on $U_r^-$. Now use \eqref{eq:cover}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $S$ be any internal set on any open $U$. Form the external set
\eqref{eq:sections} for the \emph{internal} power set $\pow(S)$ and take
\begin{equation}\label{eq:hartogs}
            \eta=\Hrt(B_{\pow(S)}),\qquad \theta=\eta+1 .
\end{equation}
Thus $\eta$ is the least ordinal admitting no injection into
$B_{\pow(S)}$. Use $\EF$ at $\theta$ and restrict the map
\eqref{eq:u} to $U$. We show that $U$ forces the negation of the
existence of \eqref{eq:triangle}.

If a nonempty subopen forced such existence, on a nonempty piece
we could take $K,a,v$ together with a chain homotopy of the normalized
maps and, by Lemma~\ref{lem:partial}, a partial horn filling function.
This uses only finitely many existential eliminations. Choose a full
cone $U_r$ in that piece. The degree $m=d_r$ is now fixed.

Internally $K_m\preceq S$ implies that $K_m$ injects into $\pow(S)$,
by sending a value of a witnessing surjection to its fiber. On an
open neighborhood $V\subseteq U_r$ of $r^+$ take a witness to this
one injection. It is injective on sections over $V$, since it
reflects equality forced on $V$. Proposition~\ref{prop:inject}
now gives an external composite of injections
\[
 \eta\xrightarrow{\ \alpha\mapsto x_{\alpha+1,r}|_V\ }
       K_{d_r}(V)\ \into\ \pow(S)(V)\ \into\ B_{\pow(S)} ,
\]
contradicting \eqref{eq:hartogs}. This proves the required negation,
and $U,S$ were arbitrary.
\end{proof}

The proof gives the same conclusion if one requires of $K$ only a
single filling operation for $J_m^0(p)$ with $m\ge3$ and asks only for
a chain homotopy $\Nch(va)\simeq\Nch u_\theta$ over $\ff$. A chain homotopy
is one witness in all degrees. Merely asserting equality of the two
maps on internal homology would allow boundary witnesses on different
open covers, which need not contain the two signed points in a common
piece.

\subsection{Transport to Dedekind cubes}

Let $\D$ have objects $B_m=[1]^m$ and all order-preserving maps.
In $\cSet=\widehat{\D}$ use \eqref{eq:box} with interval $yB_1$.
Write $\F_c$ and $\F_s$ for the two classes of open-box fibrations.
We recall the part of triangulation we need, in a form valid in IZF
\cite{completion,inside}.

For a chain $[m]$ put $D_m(B_l)=\pos(B_l,[m])$. The map taking $j$
to the vector with its first $j$ entries equal to one and all others
zero is a section of the coordinate sum $B_m\to[m]$. Thus $D_m$
is a retract of $yB_m$. Write $N$ for the nerve of a poset. The formulas
\[
 (TY)_m=\cSet(D_m,Y),\qquad
 (RZ)(B_m)=\sSet(N B_m,Z)
\]
give $T:\cSet\rightleftarrows\sSet:R$ with $T\dashv R$ and
$TR\cong\id$. Indeed $T(yB_l)=N B_l$ by the retraction. Evaluation
on a retract of a representable preserves both limits and colimits,
as the comparison maps are retracts of isomorphisms. The adjunction
follows on representables and then on their colimits. Applying $T$
to the retraction gives $T D_m=\Delta[m]$, yielding $TR\cong\id$.
In particular $T$ preserves the interval and open boxes, so $R$ sends
fibrant objects to fibrant objects.

For the other direction let $Y$ be cubically fibrant. A partial horn
in $TY$ prescribes a map into $Y$ on the subobject of $D_m$ given by
\[
 \{f:B_l\to[m]:\text{$f$ misses some }j\ne k\}
                     \ \cup\ (p\times D_m(B_l))
\]
at $B_l$. Indeed each face is the subpresheaf of maps missing its
vertex, and intersections are obtained by missing all the indicated
vertices. The horn compatibility equations are exactly the required
agreement there. The two monotone homotopies
$\mathrm{const}_k\le\max(-,k)\ge\id$ induce cubical homotopies of
$D_m$ preserving this subobject, by evaluation at each point of
$B_l$. Taking the coproduct of all problems and filling twice as in
Lemma~\ref{lem:partial} supplies a filling function. Thus $TY$ is
simplicially fibrant.

\begin{proof}[Proof of Corollary~\ref{cor:main}]
On the simplicial side, a factorization $X\to K\to1$ with the first
map having the left lifting property against $\F_s$ and the second
in $\F_s$ would give the strict bound of Section~\ref{sec:intro}.
On the cubical side suppose there were such a factorization
$RX\to Y\to1$ for $\F_c$. For every $u:X\to Z$ with $Z$ fibrant,
$Ru:RX\to RZ$ would extend to $Y$. Applying $T$ gives a strict
factorization $X\to TY\to Z$ with $TY$ fibrant. Using
$\coprod_m (TY)_m$ as a bound contradicts Theorem~\ref{thm:main}.
\end{proof}

In both presheaf categories one can still factor a map as a
monomorphism followed by a map lifting against all monomorphisms. In the slice over the target, embed the source in its
partial map classifier by taking total maps. A partial map on a
subobject extends as a partial map by composing its domain inclusion
with that subobject inclusion. This gives the required right lifting
property.

For comparison, the positive weak factorization system assertions
have a direct proof in ZFC. In either presheaf category take the set,
up to isomorphism, of inclusions into quotients of representables.
Every monomorphism is a transfinite composite of pushouts of these
inclusions. Well-order the elements of the codomain across all degrees
and at each step adjoin the image of the next representable along
its intersection with what has already been built. Taking the
pushout-product with an endpoint preserves this construction.
Hence the set of open boxes on the indicated inclusions detects all
open-box fibrations. The ordinary small object argument applies since
the domains form a set of presheaves and their sizes have a common
regular strict upper bound. This gives both weak factorization systems
and, in particular, a uniform bound for \eqref{eq:source}.

This argument proves the factorization assertions independently of
any choice of weak equivalences. For the model structures see
\cite[Corollary~8.5]{extension} for simplicial sets and \cite[Theorem~1.1]{sunzf}
for Dedekind cubes. The construction using fibrant universes in
\cite[\S 3.4]{cms} gives another approach under its universe
hypotheses. Under the model hypothesis of Section~\ref{sec:gitik},
the bound for \eqref{eq:source} and the two weak factorization system
assertions are thus each independent of IZF.

\section{A polynomial with reductions}\label{sec:poly}

In the factorization problem the linear target forced different
iterates of an arbitrary filling operation to be distinct. For an
initial algebra, initiality itself supplies the separation we need.

\subsection{What initiality forces}

In IZF consider a constant $c$ and, for each $p\in\Omega$, an
operation of arity $1+p$. An algebra is a set $T$ with the specified
constant and operations
\begin{equation}\label{eq:poly}
 C(p,a,h)\in T\qquad(a\in T,\ h:p\to T),\qquad
 t\in p\ \Longrightarrow\ C(p,a,h)=h(t).
\end{equation}
The reduction position for $C$ is the right summand $p\into 1+p$.
The constant has no reduction position. The map from reduction positions to
constructors is monic, since each fiber is subterminal. This is a
monic polynomial with reductions in the sense of \cite{swan}.
Morphisms preserve the constant and all the operations.

\begin{lemma}\label{lem:separate}
In an initial algebra for \eqref{eq:poly} one has
\begin{align}
 c=C(p,a,h)&\ \Longrightarrow\ p,\label{eq:sep1}\\
 C(p,a,h)=C(p,b,h)&\ \Longrightarrow\ p\vee(a=b).
 \label{eq:sep2}
\end{align}
\end{lemma}

\begin{proof}
We construct an algebra over $T$ that records a predicate of the
outermost constructor. Let
\[
 L=1+(\Omega\times T),\qquad
 D=\{w:\pow(L)\to\Omega:w(L)=\top\}.
\]
On $T\times D$ use the given algebra in the first component. The
second component of the constant is the predicate
$V\mapsto(\mathrm{inl}(*)\in V)$. For the main input $(a,w)$ and
the partial input $t\mapsto(h(t),z(t))$, take as second component
\[
 V\longmapsto
       \bigl(\forall t\in p\ z(t)(V)\bigr)
           \ \wedge\ \bigl(p\vee(\mathrm{inr}(p,a)\in V)\bigr).
\]
This predicate is true on $L$. Under $p$ it equals the partial input
predicate, so the reduction holds. The projection is an algebra map.
Initiality gives an algebra map in the opposite direction whose
composite with the projection is the identity. Write $d:T\to D$ for
its second component.

In \eqref{eq:sep1} test equality of the two predicates on the singleton
of the left label. The first is true and the second implies $p$.
In \eqref{eq:sep2} test on
$V=\{l\in L:p\vee(l=\mathrm{inr}(p,a))\}$.
The predicate on the left is true, since under $p$ one has $V=L$.
The one on the right therefore implies $p\vee(a=b)$.
\end{proof}

\subsection{Two applications of the reduction}

\begin{theorem}\label{thm:poly}
The sheaf model in Theorem~\ref{thm:main} satisfies the nonexistence
of an initial algebra for \eqref{eq:poly}. If $N$ is the external model of $\mathrm{ZF}+\EF$, the category
$\mathcal E=\operatorname{Sh}^{N}(\Tree)$ is an elementary topos with a natural numbers object in which the corresponding
polynomial likewise has no initial algebra.
\end{theorem}

The site, its covers, the sheaves and their morphisms in $\mathcal E$
are all taken in $N$. Viewed from a larger universe, the universal
properties still concern just these objects and arrows. Rebuilding
the category with all sheaves and maps of that larger universe would
change the assertion.

\begin{proof}
Suppose an algebra satisfying \eqref{eq:sep1}--\eqref{eq:sep2} were
given on a nonempty open. Restrict to a full cone $U_r$. For any
descendant $s$, use $p=P_s$ over $U_s$ and glue a sequence
$a_i\in T(U_{si})$ to $h$ over $P_s$. For the first application of
$C$, place the sequence in the partial argument. For the second,
place the result in the main argument and make the partial argument
constant. Thus
\begin{equation}\label{eq:twice}
                  b=C(p,c,h),\qquad
                  H_s((a_i))=C(p,b,c|_{P_s}).
\end{equation}
If two inputs to \eqref{eq:twice} eventually agree, the inner results agree on
neighborhoods of both signed points by restriction. The outer
results agree there and are both $c$ on $P_s$, hence are equal.

Conversely, equality of the outer results implies $p\vee(b=b')$ by
\eqref{eq:sep2}. The point $s^+$ is outside $P_s$, so some
neighborhood of $s^+$ forces $b=b'$. On each sufficiently late
child cone the reduction identifies these inner values with $a_i$
and $a'_i$. Thus the inputs agree eventually. By \eqref{eq:sep1} the
outer result is distinct from $c$ as a section over $U_s$. This is
external inequality of sections. They agree over $P_s$, so we cannot
infer that $U_s$ forces inequality. We have proved an external
injection
\[
           1+\left(\prod_{i<\omega} T(U_{si})\right)/{\eqev}
                      \ \into\ T(U_s).
\]

Take $\theta=\Hrt(T(U_r))$ and use \eqref{eq:recur} with constant
$c$ and operations $H_s$. Induct on $\alpha$ to show that
$x_{\alpha,s}\ne x_{\beta,s}$ for all $\beta$ with
$\alpha<\beta<\theta$ and all $s$. The case $\alpha=0$ is separation
from $c$. For $\alpha>0$ take $\ell\in L_\alpha$ and $m\in L_\beta$.
In each tail some $i$ satisfies $\ell(i)<\alpha\le m(i)$. The two
inputs on $U_{si}$ then differ by induction, so the sequences are
inequivalent. The injection just proved separates the results. At
$r$ this gives an impossible injection into $T(U_r)$.

An internal initial algebra would give the data of the lemma locally,
so we have proved internal negation. For an external initial algebra
in the sheaf category, the projection used in Lemma~\ref{lem:separate}
would have an algebra section in that category. This single section
already implies the two internal separation statements. The same
contradiction applies, without any assumption that external
initiality is stable under slicing. The sheaf category has the usual
finite limits, exponentials and subobject classifier, with the
locally constant natural numbers as natural numbers object, all
constructed in the external model.
\end{proof}

\subsection{Two principles that fail in the model}

The obstruction also refutes two principles relevant to constructive
factorization \cite[Theorem~7.1]{sunizf}. We give direct proofs so that the
logical consequences do not depend on the construction of a model
structure from either principle.

\begin{corollary}\label{cor:weak}
The model forces the negation of each of the following assertions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $q\in\Omega$ and $E:\omega\to\Omega$,
$\bigl(\forall n\ (q\vee E_n)\bigr)\Rightarrow
 \bigl(q\vee\forall n\ E_n\bigr)$.
\item Every subterminal set $p$ has a weakly initial set of covers.
That is, there is a set of surjections $B\to p$ such that for every
surjection $D\to p$ there is a map $B\to D$ over $p$ for some cover
in the set.
\end{enumerate}
\end{corollary}

\begin{proof}
Every nonempty open contains a cone $U_s$. On this cone take
$q=P_s$ and $E_n=V^+_{s,n}\cup V^-_{s,n}$. Then $q\cup E_n=U_s$
for every $n$, but the interior of $\bigcap_n E_n$ is empty. Thus no
nonempty open forces the universal principle in (i).

For (ii) we show in IZF that such covers suffice to construct an
initial algebra for \eqref{eq:poly}. By Collection over $\Omega$,
followed by taking the union of the families collected for each $p$,
we have sets $\mathcal B_p$ of covers with the stated property.
Use raw well-founded terms with a leaf for $c$ and nodes labelled
$(p,B\to p)$, for $B\to p$ in $\mathcal B_p$, with one main child
and a family of children indexed by $B$. These trees form a set. Indeed,
use finite paths with edges from the disjoint union of the arities
and label the nodes from the set of constructors with their cover
indices. Separation imposes the arities and well-foundedness, the
latter by requiring that every subset of the nodes closed under passing
from all immediate children to their parent contain every node.
Joining a given family of well-founded trees preserves
this condition by induction on each subtree.

In any algebra, evaluate a term by well-founded recursion, returning
a subsingleton of the algebra as the set of possible values. At a node
require a value for every child and require the $B$-indexed values
to agree on the fibers of $B\to p$. They then descend uniquely to a
map $h:p\to T$, so \eqref{eq:poly} gives the value. These requirements
define a partial function by Separation without deciding whether
evaluation succeeds.

Keep the terms defined in every algebra and identify them when their
values agree in every algebra. Full Separation allows both tests.
Let $T_0$ be the resulting quotient. For $a\in T_0$ choose one main
representative. Given $h:p\to T_0$, use the cover of $p$ by pairs
$(t,u)$ with $t\in p$ and $u$ representing $h(t)$. By (ii) some
$B\to p$ in $\mathcal B_p$ maps to this cover, supplying the children
at a new node. In every algebra these inputs descend to the same
partial input independently of the cover and representatives, because
equality in $T_0$ is precisely equality of all evaluations. The node
is therefore defined in every algebra, and its class is uniquely
determined. This defines the operation by unique choice. Under $p$
its class is $h(*)$ by evaluation, so it satisfies the reduction.
Every evaluation gives an algebra map out of $T_0$. Conversely, each
retained node is the operation on its children, since their classes
descend along its cover. Tree induction forces every algebra map to
agree with evaluation. Thus $T_0$ is initial, contradicting
Theorem~\ref{thm:poly}.
\end{proof}

\section{Cofinal sequence classes in a symmetric model}\label{sec:gitik}

We finish by verifying the external assumption. In Gitik's construction
the sequence at a coordinate is typically moved by permutations. Its
orbit, however, is fixed. It is the orbit that allows us to assemble
a set of sequence classes for an entire initial segment of the ordinals.

We use the symmetric-model theorem of Gitik \cite{gitik} in the
presentation of Sch{\"u}rz \cite[\S\S 2--5]{schuerz}. Specifically,
assume a countable transitive ground model $M$ of ZFC with arbitrarily
large strongly compact cardinals, no regular limit of such cardinals,
and a global well-order predicate for which Replacement holds.
Let $N$ be the symmetric extension for the finite-coordinate
stabilizers of \cite[Definition~3.1]{schuerz}. The assertion that
$N$ satisfies ZF is the model theorem. For the axioms involving
classes of witnesses and for Power Set see in particular
\cite[Theorems~10--12 and \S5]{schuerz}. By the initial segment
lemma, $N$ is a union of transitive symmetric extensions by set
forcings, so its ordinals are those of $M$. The additional
property to be proved is the simultaneous assertion \eqref{eq:lad}.

\begin{proposition}\label{prop:lad}
The symmetric model $N$ satisfies $\EF$.
\end{proposition}

\begin{proof}
Fix $\theta$ and take a ground-model regular cardinal
$\rho>\max(\theta,\kappa_1)$, where $\kappa_1$ denotes the first
strongly compact cardinal. By \cite[Lemma~6]{schuerz} the forcing
$\mathbb P_\rho$ on the coordinates below $\rho$ is a complete
subforcing and its symmetric extension lies in $N$. In $M$ we construct names for this smaller symmetric extension,
using the Boolean completion of $\mathbb P_\rho$ computed in $M$
and the group restricted to coordinates below $\rho$. Its elements extend by the identity. A name is symmetric
if it is fixed by the subgroup acting trivially on some finite set
of coordinates.

\paragraph{The coordinate sequences.}
At each infinite ground-model regular cardinal $\kappa\le\theta$ the
union of the generic stems gives a cofinal injection
$g_\kappa:\omega\to\kappa$. We recall the density argument, since
injectivity will be as important as cofinality. Stems at a coordinate
are finite partial injections. The coordinates below $\kappa_1$ are
called small. The remaining active coordinates are filled in rounds.
One may first complete a round, and then add $\kappa$ and the finite
closure of the enlarged support under the dependency map
$\mathrm{cf}'$ of \cite[\S 2]{schuerz}. Treat a small coordinate as its own dependency.
Strict dependencies decrease the ordinal, so closing a finite support
requires only finitely many new coordinates. Complete a positive number of rounds and fill any gaps
up to the common length at the existing small coordinates as needed.
Give the newly added large coordinates stems of the common length,
filling any required new small coordinates to at least that length.
This is the support extension of
\cite[Definition~2.3 and Lemma~3]{schuerz}.

At a small coordinate any missing index may be filled by clause
\textup{(P5)} of \cite[Definition~2.2]{schuerz}. At a large coordinate
the next position is filled in the prescribed order by
\textup{(P8)} or \textup{(P9)}. A dependency on a smaller large
coordinate has already been filled in that round. A missing small
dependency can first be supplied by \textup{(P5)}, passing to the new
stem by \cite[Lemma~2]{schuerz}. At each legal step the allowed set
of values belongs to a cobounded filter or a uniform ultrafilter on
the coordinate cardinal and is therefore unbounded. Thus we can both
reach any given index and put a fresh value above any prescribed
bound. This proves the two density assertions. At $\omega$ one may
also simply use the identity sequence.

\paragraph{An invariant family of names.}
A group element $\pi$ acts at a finite set of coordinates by finitely
supported permutations $\pi_\kappa$ of their \emph{values}, leaving
the indices $n\in\omega$ unchanged. Write each finite permutation on its actual support,
omitting identity coordinates. The action of \cite[Lemma~5]{schuerz} is initially defined
only on a dense domain. We spell out its density inside the chosen
initial segment.

First enlarge the support to include $\kappa_1$, the coordinates
moved by $\pi$ and their dependencies. All lie below $\rho$. Take
a positive integer $l$ larger than every index already occurring
in the enlarged stem, including the possibly sparse indices at
small coordinates. Fill all missing small positions below $l$
and finish the large rounds to length $l$ by the preceding procedure.
Passing to the condition below the resulting stem $p$ synchronizes
the domains of each coordinate and its dependency.

In its tree retain exactly the nodes which, beyond $p$, introduce
no value moved by $\pi_\delta$ at any coordinate $\delta$.
The stem is retained. This restriction is preserved by the unions,
restrictions and predecessors in \textup{(P6)}, \textup{(P7)} and
\textup{(P10)} of \cite[Definition~2.2]{schuerz}. At each step of
\textup{(P5)}, \textup{(P8)} or \textup{(P9)} the allowed set loses
at most finitely many values and remains in the prescribed filter.
The result is a condition in the domain $\mathbb P^\pi$ of the
permutation. In particular the dependency value for a later round
is fixed, since its index is beyond the synchronized stem. This
also explains the need to synchronize before thinning.

The automorphism on this dense domain extends to the Boolean
completion. Write $b_{\kappa n\xi}$
for the Boolean join of conditions whose stems contain
$(\kappa,n,\xi)$. Taking this join on the dense suborder for $\pi$
gives
\[
              \pi(b_{\kappa n\xi})=b_{\kappa n,\pi_\kappa(\xi)} .
\]
This computation uses only that stronger stems preserve specified
entries and that the permutation acts on the dense suborder. It does
not require a permutation of every condition of the original forcing.

Give the canonical name of the pair $(n,\xi)$ weight $b_{\kappa n\xi}$
in the graph name $\dot g_\kappa$. Then
$\pi\dot g_\kappa$ is interpreted by
$\pi_\kappa^{-1}\circ g_\kappa$. Injectivity of $g_\kappa$ implies that
only finitely many indices can hit the support of $\pi_\kappa$.
In particular all translates represent the same sequence modulo
eventual equality.

Form the name $\dot O_\kappa$ consisting of all these translates with
weight one. Its members are supported by $\{\kappa\}$ and are
hereditarily symmetric. The orbit name itself is fixed by every
permutation. Consequently the name for the entire function
$\kappa\mapsto O_\kappa$ on the indicated ground-model regular
cardinals is hereditarily symmetric with empty support.
By the initial segment lemma this function belongs to $N$.
Inside $N$ take the unique class in
$Q(\kappa)$ containing $O_\kappa$ for each $\kappa$. Recomputing the
quotient in $N$ allows for all representatives present there.
Replacement assembles the resulting classes.

\paragraph{All limit ordinals.}
In $M$, choose simultaneously increasing cofinal maps
$d_\lambda:\operatorname{cf}^M(\lambda)\to\lambda$ for the nonzero
limit ordinals $\lambda<\theta$. This ground-model family belongs to
$N$. Composition with $d_\lambda$ induces a well-defined map on
sequence classes. Apply it to the class at
$\kappa=\operatorname{cf}^M(\lambda)$. In $N$ the ordinal $\kappa$ is still a limit ordinal, whether or not
it is still a cardinal. Removing finitely many values leaves each
cofinal sequence cofinal, and composition with $d_\lambda$ preserves
this property. The resulting classes satisfy \eqref{eq:lad}. Adjoining
the prescribed classes at successors proves the proposition.
\end{proof}

The orbit names give an entire family of classes inside $N$.
The invariance in Lemma~\ref{lem:phi} lets us use those classes in
the recursion without choosing representatives. Hence \eqref{eq:recur} can run for every prescribed
ordinal while the source of \eqref{eq:u} remains the same countable
wedge.

\clearpage
\begingroup
\small
\pdfbookmark[1]{References}{bibsection}

\endgroup

\begin{thebibliography}{CMS20}
\setlength{\itemsep}{2pt}
\raggedright

\bibitem[Bla83]{blass}
A.~Blass. Words, free algebras, and coequalizers. \emph{Fund. Math.} \textbf{117} (1983), 117--160.
\href{https://doi.org/10.4064/fm-117-2-117-160}{doi:10.4064/fm-117-2-117-160}.

\bibitem[CMS20]{cms}
E.~Cavallo, A.~M{\"o}rtberg and A.~W.~Swan. Unifying cubical models of univalent type theory. In \emph{28th EACSL Annual Conference on Computer Science Logic (CSL 2020)}, LIPIcs \textbf{152} (2020), 14:1--14:17.
\href{https://doi.org/10.4230/LIPIcs.CSL.2020.14}{doi:10.4230/LIPIcs.CSL.2020.14}.

\bibitem[Fou80]{fourman}
M.~P.~Fourman. Sheaf models for set theory. \emph{J. Pure Appl. Algebra} \textbf{19} (1980), 91--101.
\href{https://doi.org/10.1016/0022-4049(80)90096-1}{doi:10.1016/0022-4049(80)90096-1}.

\bibitem[GSS22]{gss}
N.~Gambino, C.~Sattler and K.~Szumi{\l}o. The constructive Kan--Quillen model structure: two new proofs. \emph{Q. J. Math.} \textbf{73} (2022), 1307--1373.
\href{https://doi.org/10.1093/qmath/haab057}{doi:10.1093/qmath/haab057}.
\href{https://arxiv.org/abs/1907.05394v3}{arXiv:1907.05394v3}.

\bibitem[Git80]{gitik}
M.~Gitik. All uncountable cardinals can be singular. \emph{Israel J. Math.} \textbf{35} (1980), 61--88.
\href{https://doi.org/10.1007/BF02760939}{doi:10.1007/BF02760939}.

\bibitem[LS20]{ls}
P.~LeFanu Lumsdaine and M.~Shulman. Semantics of higher inductive types. \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{169} (2020), 159--208.
\href{https://doi.org/10.1017/S030500411900015X}{doi:10.1017/S030500411900015X}.
\href{https://arxiv.org/abs/1705.07088}{arXiv:1705.07088}.

\bibitem[Sat17]{extension}
C.~Sattler. \emph{The equivalence extension property and model structures}. Preprint (2017).
\href{https://arxiv.org/abs/1704.06911}{arXiv:1704.06911}.

\bibitem[Sat19]{completion}
C.~Sattler. \emph{Idempotent completion of cubes in posets}. Preprint (2019).
\href{https://arxiv.org/abs/1805.04126v2}{arXiv:1805.04126v2}.

\bibitem[Sch18]{schuerz}
J.~P.~Sch{\"u}rz. \emph{Gitik's model or a model of ZF where all uncountable cardinals are singular}. Diplomarbeit, Technische Universit{\"a}t Wien, 2018.
\href{https://doi.org/10.34726/hss.2018.52860}{doi:10.34726/hss.2018.52860}.

\bibitem[Str09]{streicher}
T.~Streicher. Forcing for IZF in sheaf toposes. \emph{Georgian Math. J.} \textbf{16} (2009), 203--209.
\href{https://doi.org/10.1515/GMJ.2009.203}{doi:10.1515/GMJ.2009.203}.

\bibitem[SW21]{inside}
T.~Streicher and J.~Weinberger. Simplicial sets inside cubical sets. \emph{Theory Appl. Categ.} \textbf{37} (2021), 276--286.
\href{https://arxiv.org/abs/1911.09594}{arXiv:1911.09594}.

\bibitem[Swa18]{swan}
A.~W.~Swan. \emph{$W$-types with reductions and the small object argument}. Preprint (2018).
\href{https://arxiv.org/abs/1802.07588}{arXiv:1802.07588}.

\bibitem[Sun26a]{sunzf}
Z.~Sun. \emph{Dedekind cubical sets without the axiom of choice}. Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25494225}{doi:10.5281/zenodo.25494225}.

\bibitem[Sun26b]{sunizf}
Z.~Sun. \emph{Open boxes, excluded middle and fibrant replacement in IZF}. Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25494868}{doi:10.5281/zenodo.25494868}.
\end{thebibliography}
\end{document}